\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo,courier,microtype,booktabs,tikz,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123445}
\definecolor{sea}{HTML}{006660}
\definecolor{rust}{HTML}{A33F19}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
 pdfauthor={Gabriel Arellano}, pdftitle={A linear gap in a proposed bound for rectangular queen domination}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{observation}[theorem]{Observation}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\B}{B(m,n)}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries\color{ink} A linear gap in a proposed bound\\[4pt]
for rectangular queen domination}\\[10pt]
\href{https://hexagonmath.org/users/user_5d57b546-f940-4c95-9864-6075310e706d}{Gabriel Arellano}\enspace$\cdot$\enspace 1 January 2027
\end{center}
\vspace{2pt}
\begin{abstract}
Bozóki, Gál, Marosi and Weakley asked whether every dominating set on an $m\times n$ queen's board with $m\le n$ has at least $\min\{m-1,\lfloor n/2\rfloor-1\}$ members. Their online appendix already contains an expandable placement giving eight queens on a $10\times20$ board. We show that the shortfall can grow linearly even for independent sets. A pattern of fourteen queens yields $14t$ independent dominating queens on a $15t\times30t$ board whenever $\gcd(t,6)=1$. Iterating a modular substitution of order 23 gives an upper bound of $(11m+741\lceil\sqrt m\rceil)/12$ on boards of size $m\times2m$. We give a uniform linear saving on closed subintervals of $11/6<n/m<24/11$.
\end{abstract}

\section{The question and the gap}
Number the rows and columns from zero. A queen covers its cell and all cells on its row, column and two diagonals. Write $\gamma(m,n)$ for the minimum number of queens covering the board and $i(m,n)$ for the corresponding minimum when no two queens attack one another. Throughout, the board has ordinary boundaries and $1\le m\le n$ with $n\ge2$. The second part of Question~3 in \cite[p.~15]{bgmw} asks whether
\begin{equation}\label{eq:q}
 \gamma(m,n)\ \ge\ \B:=\min\{m-1,\floor{n/2}-1\}.
\end{equation}
See also Weakley's Question~4 \cite[p.~52]{weakley}. The known general lower bound $\min\{m,\ceil{(m+n-2)/4}\}$ \cite[Theorem~7]{bgmw}, strengthened in some congruence classes by Karandikar and Dutta \cite[Theorem~4.5]{kd}, is compatible with the following result.

\begin{theorem}\label{th:main}
For positive integers $m,z$ with $m\le z^2$,
\[
 \gamma(m,2m)\le i(m,2m)\le
 \min\left\{\frac{56m+3402}{61},\,
             \frac{11m+741z}{12}\right\}.
\]
Thus \eqref{eq:q} fails for every $m\ge693$ with $n=2m$. For each integer $R\ge1$ there is a threshold $m_0(R)$ such that, for $m\ge m_0(R)$,
\[
 \frac{11}{6}+\frac{1}{6R}\le\frac nm\le\frac{24}{11}-\frac{2}{11R}
 \quad\Longrightarrow\quad
 \B-i(m,n)\ge\frac{m}{24R}.
\]
\end{theorem}

The construction uses three intervals of occupied lines. The middle interval covers columns. The outer two cover the remaining cells by diagonals of opposite slopes. The main issue in replacing each queen by a small modular solution is to keep these intervals covered across block boundaries. Section~\ref{sec:block} gives a sufficient condition. Section~\ref{sec:margin} produces an unbounded gap, and Section~\ref{sec:estimate} improves the asymptotic estimate.

Earlier constructions include pasting rectangular placements with one empty boundary row \cite[Proposition~6]{bgmw} and amplifying certain covers of square boards \cite[Theorem~5]{ow}. Here a whole band of rows is left empty. Its height grows in proportion to the shorter side.

\newpage
\section{The small counterexample}
\begin{observation}\label{obs:small}
We have $\gamma(10,20)\le i(10,20)\le8$, whereas $B(10,20)=9$.
\end{observation}

The point of departure is the \href{https://www.combinatorics.org/files/v26i4p45/10x18_8Qi.html\#Solution430}{online appendix, independent $10\times18$ table, solution 430} of \cite{bgmw}. Its entry records an expansion by two columns on the left. Add those columns, put the origin at the upper left and use $(\text{row},\text{column})$ coordinates. This gives
\[
  (1,17),\ (2,2),\ (4,8),\ (5,11),\ (6,9),\ (7,14),\ (8,5),\ (9,10).
\]
Thus the example is implicit in the authors' data. Entry 440 in the same table gives a reflected version after adding one column on each side.

\begin{center}
\begin{tikzpicture}[x=6.9mm,y=-6.9mm,font=\small]
\fill[black!3] (0,0) rectangle (20,10);
\foreach \x in {0,3}{
  \fill[rust!11] (0,\x) rectangle (20,\x+1);
  \foreach \y in {2,5,8,9,10,11,14,17}
    \fill[sea!16] (\y,\x) rectangle (\y+1,\x+1);
}
\draw[step=6.9mm,black!22,line width=.25pt] (0,0) grid (20,10);
\draw[ink,line width=.45pt] (0,0) rectangle (20,10);
\foreach \x in {0,...,9}\node[font=\scriptsize] at (-.52,\x+.5) {\x};
\foreach \y in {0,...,19}\node[font=\scriptsize] at (\y+.5,-.5) {\y};
\foreach \x/\y/\a in {1/17/A,2/2/B,4/8/C,5/11/D,6/9/E,7/14/F,8/5/G,9/10/H}{
  \fill[ink] (\y+.5,\x+.5) circle (2.65mm);
  \node[text=white,font=\footnotesize\bfseries] at (\y+.5,\x+.5) {\a};
}
\foreach \x/\y/\a in {0/0/B,0/1/H,0/3/E,0/4/B,0/6/D,0/7/F,0/12/C,0/13/G,0/15/E,0/16/A,0/18/A,0/19/H,3/0/G,3/1/B,3/3/B,3/4/H,3/6/E,3/7/C,3/12/E,3/13/D,3/15/A,3/16/H,3/18/F,3/19/A}{
  \node[text=rust,font=\footnotesize\bfseries] at (\y+.5,\x+.5) {\a};
}
\end{tikzpicture}\par\smallskip

\begin{minipage}{0.96\linewidth}\small
\textbf{Figure 1.} Each dark disc is a queen. Only rows 0 and 3 lack queens. In these rows, shaded cells without a letter lie in occupied columns. Each of the other 24 cells bears the letter of a queen on one of its diagonals.
\end{minipage}
\end{center}

\begin{proof}
Figure~1 verifies coverage. Reading the queens from A to H gives the two lists of diagonal indices $c-r$ and $c+r$,
\[
 (16,0,4,6,3,7,-3,1),\qquad (18,4,12,16,15,21,13,19).
\]
Each list is repetition-free, as are the row and column lists. This proves independence.
\end{proof}

\paragraph{Relation to the known lower bound.}
For this example both dimensions are even, $20<3\cdot10-2$ and $30\equiv6\pmod8$. Definition~4.4 and Theorem~4.5 of Karandikar and Dutta \cite[p.~11]{kd} give $\gamma(10,20)\ge(30-2)/4+1=8$. Together these bounds determine both minima. We use only the placement to refute \eqref{eq:q}.

\paragraph{From a witness to a family.}
In Figure~1 the two empty rows require a separate check of each unoccupied column. The next construction puts all empty rows along one edge and groups the columns into three intervals. This allows one rule for each interval regardless of the scale.

\newpage
\section{An interval criterion for domination}\label{sec:block}
Use the following fourteen cells $(r,c_r)$. The last two rows list the ordinary diagonal indices. All four rows of the table have distinct entries within each row.
\begin{center}
\setlength{\tabcolsep}{5.3pt}
\begin{tabular}{@{}c|rrrrrrrrrrrrrr@{}}
\toprule
$r$     &1&2&3&4&5&6&7&8&9&10&11&12&13&14\\
$c_r$   &29&20&10&19&7&9&13&16&18&11&15&17&12&14\\
\midrule
$c_r-r$ &28&18&7&15&2&3&6&8&9&1&4&5&$-1$&0\\
$c_r+r$ &30&22&13&23&12&15&20&24&27&21&26&29&25&28\\
\bottomrule
\end{tabular}
\end{center}
In particular, with brackets denoting integer intervals,
\begin{equation}\label{eq:bands}
 [9,20]\subseteq\{c_r\},\quad [-1,9]\subseteq\{c_r-r\},\quad
 [20,30]\subseteq\{c_r+r\}.
\end{equation}

Let $t\ge1$. A modular solution is a permutation $p$ of $[0,t-1]$ for which $p(j)-j$ and $p(j)+j$ each run through all residues modulo $t$. Say that $p$ has \emph{margin} $h$, for an integer $0\le h\le t$, if for every $j$ the two ordinary labels satisfy
\begin{equation}\label{eq:labels}
 D_j=t+p(j)-j,\quad S_j=p(j)+j,\qquad h\le D_j,S_j<2t-h.
\end{equation}
The shift by $t$ in $D_j$ only avoids negative labels.

\begin{lemma}\label{lem:tile}
If a modular solution $p$ has margin $h$, put $M=15t+h$. There are $14t$ independent dominating queens on $M\times2M$, at
\begin{equation}\label{eq:tile}
          (rt+j+h,\ c_rt+p(j)+h),\qquad 1\le r\le14,\quad 0\le j<t .
\end{equation}
The same number suffices on every $m\times n$ with
$14t\le m\le M$ and $23t+h\le n\le2M$.
\end{lemma}

\begin{proof}
Equality of any two row, column, difference or sum indices first gives equality of $j$ by reduction modulo $t$. Subtracting the identical local terms gives the same base index, hence the same $r$. This proves independence.

Every row from $t+h$ onwards is occupied. Consider a cell $(x,y)$ with $x<t+h$. If $9t+h\le y<21t+h$, its column is occupied by \eqref{eq:bands}. There are two cases left.

\smallskip\noindent
\emph{Left strip.} For $y<9t+h$ choose $j$ with $p(j)-j\equiv y-x\pmod t$. From \eqref{eq:labels}, $h-t\le p(j)-j<t-h$, so
\[
           -2<\frac{y-x-(p(j)-j)}{t}<10 .
\]
This integer is $c_r-r$ for some $r$ by \eqref{eq:bands}. The corresponding queen in \eqref{eq:tile} therefore has difference $y-x$.

\smallskip\noindent
\emph{Right strip.} For $y\ge21t+h$ choose $j$ with $S_j\equiv x+y-2h\pmod t$. Now
\[
            19<\frac{x+y-2h-S_j}{t}<31 .
\]
By \eqref{eq:bands} the quotient equals $c_r+r$ for some $r$. This gives the required sum diagonal. Finally, all queens have row at least $t+h$ and column at least $7t+h$. Keeping the last $m$ rows and last $n$ columns thus retains every queen and preserves all attacks between retained cells.
\end{proof}

\newpage
\section{Choosing the modular placement}\label{sec:margin}

The use of modular solutions inside blocks goes back to Pólya for full square placements \cite[pp.~10--11 and Theorems~6, 9]{bs}. The independence step also follows from the more general product in \cite[Corollary~2.1]{baca} by padding the base to a square with empty rows, viewing its occupied cells as arcs and using the same modular solution in each. Domination requires additional information. For instance, replacing the central queen of a $3\times3$ board by the order-five doubling permutation leaves $(0,4)$ uncovered on the $15\times15$ board. The possible differences lie in $[-2,2]$, and all sums are at least 10.

\begin{lemma}\label{lem:linear}
Suppose $\gcd(t,6)=1$ and $0\le4h\le t$. Then
$p(j)=(2j+2h)\bmod t$ is a modular solution with margin $h$.
\end{lemma}
\begin{proof}
The three slopes modulo $t$ are $2,1,3$, all invertible. Write $p(j)=2j+2h-at$ with $a\in\{0,1,2\}$. In the table below the endpoints for $j$ are real, and $j$ takes integer values inside the indicated half-open interval.
\begin{center}\small
\begin{tabular}{@{}cccc@{}}
\toprule
$a$ & Range of $j$ & $D_j$ & $S_j$\\
\midrule
$0$ & $[0,t/2-h)$ & $t+j+2h$ & $3j+2h$\\
$1$ & $[t/2-h,t-h)$ & $j+2h$ & $3j+2h-t$\\
$2$ & $[t-h,t)$ & $j+2h-t$ & $3j+2h-2t$\\
\bottomrule
\end{tabular}
\end{center}
For example, in the second row $t/2-h\le S_j<2t-h$ and $t/2-h\ge h$. Substitution at the endpoints gives \eqref{eq:labels} in all three rows.
\end{proof}

Taking $h=0$ already gives $i(15t,30t)\le14t$, a shortfall of at least $t-1$ from \eqref{eq:q}. For instance, $t=5$ gives 70 queens on $75\times150$, where the proposed bound is 74.

To cover every $m\times2m$, take the least $t\ge\ceil{4m/61}$ coprime to 6 and $h=\floor{t/4}$. Then $M=\floor{61t/4}\ge m$ and $61t\le 4m+243$, since one of any four consecutive integers is coprime to 6. If $14t\le m$, Lemma~\ref{lem:tile} applies. Otherwise the $m$ cells $(r,2r)$, $0\le r<m$, suffice. In either case
\[
            61i(m,2m)\le 61\cdot14t\le56m+3402 .
\]
This is strictly below $61(m-1)$ for $m\ge693$.

\subsection*{A larger margin by composition}
For $0\le a<23$ let $P(a)$ be entry $a$ of the following zero-indexed list
\begin{equation}\label{eq:P}
(6,16,14,5,18,4,22,20,2,10,13,9,12,0,11,19,21,1,3,7,15,17,8).
\end{equation}
The three lists $P(a)$, $22+P(a)-a$ and $P(a)+a$ are permutations modulo 23. Both of the last two have minimum 6 and maximum 38 as ordinary integers. These finite checks are all that the iteration needs from the list.

\newpage
\begin{lemma}\label{lem:prod}
If a modular solution $p$ has order $t$ and margin $h$, then
\[
  p'(at+j)=tP(a)+p(j)\qquad(0\le a<23,\quad 0\le j<t)
\]
is a modular solution of order $23t$ and margin $6t+h$.
\end{lemma}
\begin{proof}
Its difference and sum labels are respectively
\[
    t(22+P(a)-a)+D_j,\qquad t(P(a)+a)+S_j.
\]
If two column or diagonal labels agree modulo $23t$, reducing modulo $t$ first identifies $j$. Cancelling the local labels and dividing by $t$ then identifies $a$ modulo 23. Thus each residue occurs once for each family. By the bounds after \eqref{eq:P}, both diagonal labels lie in
$[6t+h,40t-h)$, which gives the claimed margin.
\end{proof}

\section{The asymptotic estimate}\label{sec:estimate}
Take a modular solution of order $s$ coprime to 6 and margin zero from Lemma~\ref{lem:linear}. After $d\ge0$ applications of Lemma~\ref{lem:prod}, write $q=23^d$. The final order $t$, margin $h$, board height $M$ and number $K$ of queens satisfy
\begin{equation}\label{eq:recur}
 t=qs,\qquad 11h=3(t-s),\qquad 11M=(168q-3)s,\qquad 12K=11M+3s .
\end{equation}
Indeed, $11h=3(t-s)$ holds initially and is preserved by $(t,h)\mapsto(23t,6t+h)$. The last two identities follow from $M=15t+h$ and $K=14t$.

Put $L=\max\{m,\ceil{n/2}\}$ and $A=168q-3$. Choose the least integer $s$ coprime to 6 strictly greater than $11L/A$. Then
\[
   11L<11M\le11L+4A,\qquad s\le L/q+4.
\]
In particular $M\ge L$. By \eqref{eq:recur} and integrality of $s$,
\begin{equation}\label{eq:budget}
        12K\le 11L+672q+3\floor{L/q}.
\end{equation}
On the board $m\times2m$, we have $L=m$. If $K\le m$, we can crop as in Lemma~\ref{lem:tile}, since $2m\ge28t\ge23t+h$. If $K>m$, use the placement $(r,2r)$ again. Thus \eqref{eq:budget} bounds $12i(m,2m)$ for every $d$. For a general rectangle the same bound holds whenever its right side is strictly below $12\B$. Indeed, this forces $K<m$ and $2K<n$, so both cropping conditions hold.

Take any positive integer $z$ with $L\le z^2$ and choose $q=23^d$ with $q\le z<23q$. Then $L/q\le z^2/q<23z$. The right side of \eqref{eq:budget} is at most $11L+741z$, proving the second bound of Theorem~\ref{th:main}.

For the aspect ratios, fix an integer $R\ge1$ and suppose
\[
  11m+m/R\le 6n,\qquad 11n+2m/R\le24m .
\]
Then $L\le2m$ and $12\B\ge11L+m/R-18$. For $n\le2m$ this follows from $L=m$ and $12\B\ge6n-18$. For $n>2m$ use $2L\le n+1$ and $\B=m-1$.

Fix a power $q=23^d\ge24R$. If $m\ge2800Rq$, then $672q+18\le m/(4R)$ and $3\floor{L/q}\le m/(4R)$. Thus \eqref{eq:budget} gives $12K\le12\B-m/(2R)$. Cropping yields
\[
                    \B-i(m,n)\ge m/(24R).
\]
This proves the theorem. Increasing $R$ moves the two endpoints out towards $11/6$ and $24/11$, respectively.\hfill$\square$

\newpage
\section*{Contributions, AI use and verification}

Gabriel Arellano proposed searching for small, directly checkable counterexamples using techniques from an ongoing queens project. He selected rectangular domination and its infinite family for further development, requested an independent adversarial review and a prior-art search, and suggested formal verification in Lean.

OpenAI's ChatGPT and its computational agents developed the mathematics, wrote the paper and code, and performed the literature search and checks. This included finding the fourteen-queen pattern in \eqref{eq:bands} and the permutation in \eqref{eq:P}, controlling the margin and deriving the estimates. The eight-queen example comes from the data in \cite{bgmw}. Section~\ref{sec:margin} credits the earlier product constructions.

\paragraph{Scope of verification.}
In the ancillary files, \texttt{Rectangles.lean} proves the interval construction and cropping. \texttt{Iteration.lean} proves the substitution and estimates. \texttt{Check.lean} uses bounded cells and absolute distances to restate the conclusions. See \texttt{eight}, \texttt{family}, \texttt{finite\_iteration} and \texttt{uniform\_gap}. In \texttt{Release.lean}, \texttt{both} supplies one witness for both bounds, and \texttt{proposed\_bound\_false} drops independence. The results are statements about placements. The lower bound from \cite{kd}, source attribution and priority are outside the formalization.

Run \texttt{python3 anc/verify.py} for elementary tests and \texttt{python3 anc/rebuild.py} for a clean build, axiom report and kernel replay with Lean 4.28.0 and its bundled library. An independent AI agent read the principal statement types and definitions without the paper or proofs. No human has checked and understood any part of the mathematical contribution.

\begingroup\small\raggedright

\endgroup
\end{document}